\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Exactly uniform distances between independent random points: the plane is the minimum dimension},pdfauthor={John Tripodo},pdfsubject={Geometric probability and inverse distance distributions}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}{Proposition}
\newtheorem{lemma}{Lemma}
\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\U}{\mathrm{Unif}}
\title{Exactly uniform distances between independent random points: the plane is the minimum dimension}
\author{John Tripodo}
\date{December 2026}
\begin{document}
\maketitle
\begin{abstract}
Can the Euclidean distance between two independent points drawn from a single probability law be exactly uniform over the full range of possible distances?
We construct an explicit, absolutely continuous probability on the disk of radius \(1/2\) in the plane for which the distance between independent samples is exactly uniform on \([0,1]\). The density is a positive harmonic tilt of projected sphere area, and is centrally symmetric but not rotationally invariant. On the line, such a distance distribution is impossible, so the minimum Euclidean dimension is two. We also show why neither a rotation-invariant planar law nor a square-integrable planar density can produce the target distribution. A direct mixed-moment proof uses a binomial convolution and a finite telescoping identity. The actual planar law, its probability normalization, positivity, exact distance pushforward, and the impossibility on the real line have been machine-checked in Lean.
\end{abstract}

\section{Introduction}
The distribution of interpoint distances is a classical topic of geometric probability. Much of the literature starts with a specified spatial distribution and computes its distance law; see, for example, the general density formula of Tu and Fischbach~\cite{TuFischbach}, and the recent treatment of beta-type and shell distributions by Bak\'o--Szab\'o and Fodor~\cite{BakoFodor}.
Here we address the inverse question: prescribe the distance law and find a single measure producing it.

A public question posed in March 2022~\cite{JtbQuestion} asks whether independent samples from one bounded Euclidean probability can have uniform distance on the full interval from zero to the diameter of the support. By scaling we may fix the diameter to one and seek \(\U[0,1]\). We give a planar construction; isometric inclusion then gives existence in every higher ambient dimension.

In the broader problem for measured metric spaces, Aldous, Blanc and Curien~\cite{ABC} ask which probability laws can arise as the distance between independent samples. Gross~\cite{Gross} explicitly realizes the uniform law on the circle with its arc-length metric and on an infinite weighted Hamming cube, and obtains a broader feasibility theorem by varying the metric. Neither construction uses the ordinary Euclidean distance in a fixed finite-dimensional plane. The one-dimensional obstruction is classical: the characteristic function of an independent difference is nonnegative, whereas that of a symmetric uniform law changes sign; see Did's 2014 answer~\cite{Did}. Our contribution is the explicit positive planar Euclidean law, not the general metric-space feasibility of uniform distances or the real-line obstruction.

Our construction is not the mixture of distance laws obtained by choosing a common random radius for both endpoints. There is one fixed planar law, and the endpoints are drawn independently from it. The resulting pair-distance distribution has no atoms, and its cumulative distribution is exactly \(r\) for \(0\le r\le1\).

The problem can also be viewed as finding a nonnegative probability whose difference autocorrelation has a prescribed radial average. Spherical convolution roots have an established theory~\cite{Ziegel}; however, square roots of positive-definite functions alone do not supply the nonnegative planar density required here. The key is an explicit sequence of angular coefficients with a uniform positivity margin.

\begin{theorem}\label{thm:main}
Let \(b_k=4^{-k}\binom{2k}{k}\) and \(c_k=b_k\sqrt{(4k+1)/2}\) for \(k\ge1\). For \(|z|<1\), set
\[
  H(z)=1+2\sum_{k\ge1} c_k\operatorname{Re}(z^{2k}).
\]
There is an absolutely continuous probability \(\mu\) on \(\C\) with full support the closed disk of radius \(1/2\), given in its interior by the density
\[
  \frac{2}{\pi\sqrt{1-4|x|^2}}\,H(2x)
  \quad\text{with respect to planar area}.
\]
It is invariant under \(x\mapsto -x\), but not under \(x\mapsto ix\). If \(X,Y\) are independent with law \(\mu\), then
\[
                    |X-Y|\sim\U[0,1].
\]
Moreover \(H(z)>5/48\) on the open unit disk.
\end{theorem}

\paragraph{Idea of the proof.}
Keep the radial distribution of the projection of uniform sphere area and change only its angular dependence. For even angular modes, the independence expansion of the distance moments involves the squares \(c_k^2\). The distance moment of order \(2n\) depends only on \(c_k^2\) for \(2k\le n\). The desired coefficients are therefore suggested by a triangular moment system; the finite telescoping certificate below proves that the same choice solves every equation, including the intervening odd values of \(n\). The additional difficulty is positivity of the infinite harmonic series. We control it by separating a positive Poisson-kernel term from a uniformly bounded residual.

\section{A positive harmonic tilt}
Consider the height-angle coordinates \(t\in[-1,1]\) and \(\theta\in[0,2\pi]\) of the unit sphere. Normalized sphere area is the product measure \(dt\,d\theta/(4\pi)\). Its horizontal complex coordinate is
\[
                    z=\sqrt{1-t^2}\,e^{i\theta}.
\]
We first prove that multiplying this product measure by \(H(z)\) gives a probability, then set \(X=z/2\). The equator \(t=0\) has zero product measure, so values there are immaterial.

\begin{lemma}\label{lem:pos}
The defining series of \(H\) converges absolutely on \(|z|<1\), and \(H(z)>5/48\).
\end{lemma}
\begin{proof}
The central binomial ratio gives
\[
 \frac{c_{k+1}^2}{c_k^2}
  =1+\delta_k,\qquad
 \delta_k=\frac{1}{(4k+1)(2k+2)^2},\qquad c_1^2=\frac58.
\]
The coefficients increase. An elementary induction gives
\[
 c_k^2\le\frac{10k}{15k+1}\le\frac23 .
\]
Indeed, the first inequality is equality for \(k=1\), and substitution of \(1+\delta_k\) shows
\((10k/(15k+1))(1+\delta_k)\le 10(k+1)/(15k+16)\)
for \(k\ge1\), by clearing positive denominators. Therefore \(c_k\) converges to \(c_*\le\sqrt{2/3}\). Since \(c_k<1\),
\[
  0\le c_{k+1}-c_k\le\frac{\delta_k}{2}
       \le \tau_k-\tau_{k+1},
  \qquad \tau_k=\frac{1}{32k(k+1)}.
\]
The last inequality follows directly from
\(2k(k+2)\le(4k+1)(k+1)\).
It follows that \(0\le c_*-c_k\le \tau_k\) and
\(\sum_{k\ge1}(c_*-c_k)\le1/32\).

The geometric series decomposes the harmonic tilt as
\[
 H(z)=c_*\left(1+2\operatorname{Re}\frac{z^2}{1-z^2}\right)
       +(1-c_*)-2\sum_{k\ge1}(c_*-c_k)\operatorname{Re}(z^{2k}).
\]
The first parenthesis equals \((1-|z|^4)/|1-z^2|^2\), so it is nonnegative. The sum without the factor of \(-2\) converges uniformly even on the closed disk and has absolute value at most \(1/32\). Hence
\[
          H(z)\ge1-\sqrt{2/3}-\frac1{16}>\frac5{48}.
\]
Absolute local convergence of the original series follows from \(c_k\le1\).
\end{proof}

At any fixed height other than the null equator the radius is strictly less than one, so termwise azimuthal integration gives mean \(1\) for \(H\). By positivity and Tonelli's theorem the tilted joint measure has total mass one. In particular, it is not necessary to assume a uniform upper bound for \(H\) on the entire disk.

The unscaled horizontal coordinate, denoted \(Z\), has area density \(H(z)/(2\pi\sqrt{1-|z|^2})\) on the unit disk: the two height choices above a given radius provide the usual Jacobian factor for projection of sphere area. Scaling \(Z\) by \(1/2\) gives the stated density of \(\mu\). No mass lies on the boundary, and every nonempty open subset in the disk interior has positive mass. Thus the closed support is the full disk. Central symmetry follows from \(H(-z)=H(z)\).

\section{Explicit mixed moments}
Write
\[
R_n=\frac12\int_{-1}^{1}(1-t^2)^n\,dt
       =\frac{4^n(n!)^2}{(2n+1)!},\qquad n\ge0.
\]
The integral follows from \(R_0=1\) and
\((2n+3)R_{n+1}=(2n+2)R_n\), obtained by integrating the derivative of \(t(1-t^2)^{n+1}\).

Let \(M(a,b)=\E[Z^a\overline{Z}^{\,b}]\). At fixed radius \(r<1\) we have \(Z^a\overline Z^{\,b}=r^{a+b}e^{i(a-b)\theta}\). Absolute convergence justifies integrating its product with \(H\) term by term in angle. The only surviving frequency is zero. Specifically,
\begin{equation}\label{eq:mixed}
 M(a,b)=
 \begin{cases}
 R_a,& a=b,\\
 c_k R_{\max(a,b)},& |a-b|=2k>0,\\
 0,& |a-b|\text{ odd}.
 \end{cases}
\end{equation}
Fubini applies to the full integral since \(|Z^a\overline{Z}^{\,b}|\le1\) and the positive tilted measure is finite. In the second case, the angular integral contributes \(c_kr^{2k}\); the total radial power is \(a+b+2k=2\max(a,b)\).
In particular \(\E Z^2=c_1R_2>0\), whereas rotation by a quarter-turn would negate that moment. The law is therefore nonradial.

Let \(W\) be an independent copy of \(Z\). For each \(n\ge0\), expansion of
\((Z-W)^n(\overline Z-\overline W)^n\), followed by independence, gives
\begin{equation}\label{eq:double}
 \E|Z-W|^{2n}
 =\sum_{a,b=0}^{n}\binom na\binom nb(-1)^{a+b}
       M(a,b)M(n-a,n-b).
\end{equation}
For a surviving term in~\eqref{eq:double}, \(a-b\) is even and thus the sign is \(+1\). Fix \(a-b=2k\ge0\) and put \(i=n-a,\ j=b\), so \(i+j=n-2k\). The binomial factors become \(\binom ni\binom nj\), and the radial factors are \(R_{n-i}R_{n-j}\). The terms with \(a<b\) have the same contribution as the reflected terms with \(a>b\). Their combined coefficient is \(2c_k^2=(4k+1)b_k^2\) for \(k>0\), and the coefficient of the diagonal \(k=0\) is one.

The generalized binomial coefficients satisfy, for \(0\le i\le n\),
\[
 \binom ni R_{n-i}=R_n\binom{n+1/2}{i}.
\]
This follows either by the above factorial expression, or by the successive ratio in \(i\). The generalized Vandermonde identity then gives
\begin{equation}\label{eq:conv}
 \sum_{i+j=n-2k}\binom ni R_{n-i}\binom nj R_{n-j}
      =R_n^2\binom{2n+1}{n-2k}.
\end{equation}
Here all indices are nonnegative integers. The identity follows by taking the indicated coefficient in the product of the two binomial series \((1+x)^{n+1/2}\), or by formal polynomial coefficient identities. Consequently, setting \(b_0=1\),
\begin{equation}\label{eq:target}
 \E|Z-W|^{2n}
  =R_n^2\sum_{k=0}^{\lfloor n/2\rfloor}
                (4k+1)b_k^2\binom{2n+1}{n-2k}.
\end{equation}

\section{A finite telescoping certificate}
To evaluate the last sum, define for \(m,k\ge0\)
\[
 f_m(k)=
 \begin{cases}
 \displaystyle
 \frac{(4k+1)b_k^2(2m)!}{(m-2k)!(m+2k+1)!},& 2k\le m,\\[4pt]
 0,&2k>m.
 \end{cases}
\]
For \(m\ge1\) put
\[
 g_m(k)=-\frac{2k^2(m+2k)(m+2k+1)}{m(4k+1)}f_m(k).
\]
A finite certificate, valid for every \(m\ge1,\ k\ge0\), is
\begin{equation}\label{eq:telescoping}
 m^2 f_m(k)-(2m-1)^2 f_{m-1}(k)=g_m(k+1)-g_m(k).
\end{equation}
For completeness, the two elementary ratios used to check~\eqref{eq:telescoping} are
\begin{align*}
 f_{m-1}(k)&=
 f_m(k)\frac{(m-2k)(m+2k+1)}{2m(2m-1)},\\
 g_m(k+1)&=
 -\frac{(2k+1)^2(m-2k)(m-2k-1)}{2m(4k+1)}f_m(k).
\end{align*}
The second ratio follows from \(b_{k+1}/b_k=(2k+1)/(2k+2)\). Both equalities remain valid at the support boundary, because the missing terms have a vanishing factor (or both sides are zero). Substitution and cancellation proves~\eqref{eq:telescoping}.

Write \(F_m=\sum_{k\ge0} f_m(k)\). Since \(g_m(0)=0\) and all sufficiently large terms vanish, summing~\eqref{eq:telescoping} gives
\[
 m^2F_m=(2m-1)^2F_{m-1},\qquad F_0=1.
\]
Thus
\[
 F_m=4^{-m}\binom{2m}{m}^{2}.
\]
By the definition of \(f_n(k)\), the sum in~\eqref{eq:target} is \((2n+1)F_n\). Together with
\(R_n(2n+1)\binom{2n}{n}=4^n\) this yields
\[
                       \E|Z-W|^{2n}=\frac{4^n}{2n+1}.
\]
The scaled distance \(|X-Y|=|Z-W|/2\) is supported on \([0,1]\), and its \(2n\)-th moment is \(1/(2n+1)\), exactly that of the uniform law, for every \(n\ge0\).

If two probability measures on \([0,1]\) share all even moments, their pushforwards under \(x\mapsto x^2\) share all ordinary moments. Compact moment determinacy (polynomial approximation of continuous functions) gives equality of the pushforwards, and the square-root inverse gives equality of the original measures. Applying this observation finishes the proof of Theorem~\ref{thm:main}.

\section{Sharp dimension and necessary anisotropy}
\begin{proposition}
For a nondegenerate bounded Euclidean law, the distance between independent samples can be exactly uniform on \([0,\operatorname{diam}(\operatorname{supp}\mu)]\) if and only if the ambient dimension is at least two, in the sense that such a law exists in each of those dimensions.
\end{proposition}
\begin{proof}
Existence in dimension two is Theorem~\ref{thm:main}; isometric inclusion in higher dimensions preserves the distance law (without requiring a full-dimensional density there). For impossibility on the line, use the standard characteristic-function argument of~\cite{Did}, scaled to diameter one. For independent real \(X,Y\) with a common distribution and any real \(s\),
\[
 \E\cos(s|X-Y|)
 =\E\cos(s(X-Y))
 =|\E e^{isX}|^2\ge0.
\]
But if \(|X-Y|\sim\U[0,1]\), the left-hand side at \(s=3\pi/2\) is \(\sin(s)/s=-1/s<0\), a contradiction.
\end{proof}

\begin{proposition}
No rotation-invariant planar probability, about any centre, has independent-pair distance law \(\U[0,1]\).
\end{proposition}
\begin{proof}
Translate the centre to zero. Since the distance is almost surely at most one, the support has diameter at most one (otherwise neighborhoods of two support points would yield a positive probability of larger distance). Rotational invariance implies the support lies within radius \(1/2\). Set \(m_j=\E|X|^j\). The mean is zero and the covariance is \((m_2/2)I_2\). The second moment of the distance gives \(2m_2=1/3\), while \(m_4\le m_2/4\) by the support bound. Expanding the fourth moment, using independence and isotropy, now gives the impossible inequality
\[
 \frac15=2m_4+4m_2^2\le\frac12m_2+4m_2^2=\frac7{36}<\frac15.
\]
\end{proof}

\begin{proposition}
No planar probability with a square-integrable area density has independent-pair distance law \(\U[0,1]\).
\end{proposition}
\begin{proof}
For a density \(f\in L^2(\R^2)\), Cauchy--Schwarz gives
\[
 \Pr(|X-Y|\le h)
   =\int_{|u|\le h}\int_{\R^2} f(x)f(x+u)\,dx\,du
   \le \pi h^2\|f\|_2^2.
\]
The target distribution makes the left-hand side \(h\) for every \(0<h\le1\), which is impossible as \(h\downarrow0\).
\end{proof}

These obstructions prove that an attaining planar law cannot be rotation invariant or have a square-integrable area density. Our example is absolutely continuous despite its unbounded boundary density; these statements do not assert that every attaining law has a boundary singularity of the same form, or classify all attaining laws.

\section{Formal verification and scope}
The central formal statement is \texttt{PlanarUniform.literal\_planar\_distance\_uniform}.
For the explicitly defined measure \texttt{planarMeasure} on \(\C\), it proves the equality of measures
\[
 (\operatorname{dist})_*(\texttt{planarMeasure}
                          \otimes\texttt{planarMeasure})
       =\operatorname{Leb}|_{[0,1]} .
\]
The proof development includes normalization and positivity, the literal height-angle measure, exact mixed moments, double binomial expansion and regrouping, generalized Vandermonde, telescoping, compact moment determinacy, zero mass outside the scaled half-disk, and the nonradial quarter-turn witness. The theorem \texttt{PlanarUniform.real\_no\_uniform\_iid\_distance} formally proves the real-line impossibility for every real probability (not just a proposed one-dimensional density). The radius is set to zero at the single null height \(t=0\) to make the interior positivity bound pointwise applicable. The machine proof of compact moment determinacy uses the exponential moments of the square map instead of polynomial approximation. The code checks every natural-number moment and the final equality of measures, not merely a finite list of moments. The area-density Jacobian and central symmetry, and the supplementary rotation-invariant and \(L^2\) impossibilities, are written proofs here.

The exact distance marginal does not imply that all edges in a finite sample are independent or separated. In particular it gives no construction of a finite planar point set with pairwise distinct distances at prescribed spacing, and no solution of Erd\H{o}s's discrete distance problem. Our result addresses only the independent-pair continuum law.

\paragraph{Contribution and verification disclosure.}
The work was developed primarily with AI assistance, including mathematical exploration, proof development, formalization, manuscript preparation and independent AI review. These checks do not constitute human mathematical review. The separate Lean source package records the pinned toolchain and theorem mapping. Strict kernel replay and independent proof substitution passed, followed by a protected run of Lean's Comparator on all seven Challenge declarations. The latter compared the quantitative positivity, normalization, zero mass outside the half-disk, literal distance law, quarter-turn witness, planar existence, and real-line impossibility statements. The Solution depends only on the three standard Lean axioms. This verification concerns the stated formal claims and exact source, not the paper's additional written propositions or a judgment of novelty. No claim of worldwide priority is made.

\end{document}